\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=26mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\im}{\operatorname{im}}

\newcommand{\HH}{\mathrm H}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\EE}{\mathcal E}
\newcommand{\Ext}{\operatorname{Ext}}

\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Spec}{\operatorname{Spec}}
\title{What finite restriction tests miss:\\monodromy on a triangle and a shared-scalar remedy}
\author{An Ju}
\date{January 2, 2027\\\small AI-generated mathematical manuscript; independently AI-checked, not human peer-reviewed}
\begin{document}
\maketitle
\begin{abstract}
For an elementary abelian $2$-group of rank at least three, we construct
nonisomorphic modules, even stably, with the same numerical restriction
data in every positive degree. We allow all finite commutative coefficient
algebras and all augmented flat maps from their dual numbers, including
nonlinear maps. The source consists of the original global classes.
In a family built from a triangle of lines the measurements see the
dimensions of rational eigenspaces of the gluing matrix but not its
Jordan lengths. We recover its full similarity class in any one positive
degree by changing the source: allow coefficients in a single truncated
ring shared across three tests, rather than independent coefficients
or just ground-field scalars.
\end{abstract}

\section{The three sources}
Fix a field $k$ of characteristic two. For $G=(C_2)^d$ with fixed
generators write $A=kG=k[T_1,\dots,T_d]/(T_i^2)$, where $T_i$ is the
$i$th generator minus one. Let $R$ be a nonzero finite-dimensional
commutative $k$-algebra. A test is a flat augmented $R$-algebra map
\[
 \phi:R[w]/(w^2)\longrightarrow A_R=R\otimes_k A .
\]
For a finite-dimensional $A$-module $M$ and $m\ge1$, extend scalars
on a class and restrict along $\phi$, obtaining
\begin{equation}\label{eq:test}
 \rho:\HH^m(G,M)\longrightarrow
 L=\Ext^m_{R[w]/(w^2)}(R,R\otimes_k M).
\end{equation}
Given a unital $k$-subalgebra $B\subseteq R$, put
\[
 F_m^B(\phi,M)=\dim_k L-\dim_k(B\cdot\im\rho).
\]
The ordinary numerical test here is $B=k$. In particular a product of
rings tests several restrictions of the \emph{same} class jointly.
Taking $B=R$ allows the full span. We will need a third choice, intermediate
scalars. These are algebra restrictions, not just subgroup restrictions.
The data record dimensions, not the individual maps or a functor on tests.

\begin{theorem}\label{thm:main}
Let $d=3+t$, $t\ge0$. For every $r\ge1$ there is a family $M_J$ of
dimension $6r\,2^t$, indexed by $J\in\mathrm{GL}_r(k)$ with $I+J$
invertible, with the following properties for fixed $r$.
\begin{enumerate}
\item Stable isomorphism, isomorphism, and similarity of the matrices
are equivalent within the family.
\item Fix \emph{any} $m\ge1$. Equality of $F_m^k$ for every test is
equivalent to equality of $\dim_k\ker(J-\lambda I)$ for every
$\lambda\in k^\times$. In particular equality in one degree implies
equality in every positive degree. All $F_m^R$ are independent of $J$.
\item In that same degree, the shared-scalar tests of
Section~\ref{sec:repair} determine the entire similarity class.
\end{enumerate}
\end{theorem}
Here stable isomorphism means isomorphism after adding projectives
on either side. The numerical tests are unchanged by such additions:
projectives over $A$ are free and remain projective on restriction by
finite flatness. The periodic complex for a free module over the dual
numbers has zero positive cohomology.

\paragraph{Contrast and precedents.}
For two generators, a family of single-point truncations with the
original $k$-source already detects stable types in one degree fixed
from a dimension bound \cite[Theorem 1.1]{RP}. The rank-one case follows
from the two Jordan blocks of sizes one and two: the identity test with
the dual-number generator sent to $T_1$ alone has zero defect, but taking
it twice jointly counts the trivial summands. Thus the failure here
starts at rank three.

The periodic tensor resolution and the global linear operator are
classical; see \cite{DP,BP}. Compare \cite[Section 5]{FP} for vanishing
of individual classes at field-valued $\pi$-points; we do not identify
our maps modulo equivalence of $\pi$-points. The dependence of section
counts on bands on cycles of rational curves, including the exceptional
zero-multidegree case, is already explicit in
\cite[Theorems 2.1--2.2]{DGK}. The node calculation below is the
classical ideal dichotomy of \cite[Theorem 1(i)]{Ran}.
Our question is what survives after taking numerical images in
\eqref{eq:test}, including over nonreduced rings, and which change of
scalars restores the missing data. We make no priority claim.

\section{A presentation on the triangle}
Write $T_1,T_2,T_3$ as the first three variables, and the remaining ones
as $\epsilon_1,\dots,\epsilon_t$. Let $U=V=k^{3r}$. On $N_J=U\oplus V$
the first three variables kill $V$ and map $U$ to $V$ by the
coefficients of
\begin{equation}\label{eq:pencil}
 P_J(x,y,z)=
 \begin{pmatrix}
 xI&zI&0\\
 0&yI&xI\\
 yJ&0&zI
 \end{pmatrix}.
\end{equation}
All pairwise products act by zero. Set
$S_0=k[\epsilon_1,\ldots,\epsilon_t]/(\epsilon_i^2)$ and
$M_J=N_J\otimes_k S_0$, with the last variables acting by multiplication.
This is induction from the first three factors, not inflation. Write
$\omega=\prod_i\epsilon_i$, with empty product one.

Let $C$ be $xyz=0$ in $\PP^2_k$ with inclusion $\iota$.
The determinant is $(xyz)^r\det(I+J)$ by elimination. Hence we have
\begin{equation}\label{eq:bundle}
 0\longrightarrow U\otimes\OO(-1)
 \xrightarrow{P_J}V\otimes\OO\longrightarrow
 \iota_*\EE_J\longrightarrow0 .
\end{equation}
Indeed the cokernel is a rank $r$ bundle on $C$. To see this even
at the nodes, whenever one coordinate is a unit the matrix is equivalent
to $\mathrm{diag}(I_{2r},xyz I_r)$. For example at $x$ use columns
one and three to eliminate the first two block rows; the residual
coefficient is $yz(I+J)/x$. At $y$ and $z$ the residual coefficients
are $xz(I+J^{-1})/y$ and $xy(I+J)/z$, up to invertible factors.
These operations work over arbitrary commutative $k$-algebras.

On the components $x=0,y=0,z=0$, in that order, the quotient to
$\OO(1)^r$ is given respectively on $v=(v_1,v_2,v_3)$ by
\begin{equation}\label{eq:rows}
 yv_1+zv_2,\qquad zv_2+xv_3,\qquad xv_3+yJv_1 .
\end{equation}
Each row kills the specialized pencil and is surjective, hence gives
the asserted identification by equal ranks. Use coordinates
$(a,b)=(y,z),(z,x),(x,y)$ on these lines. Traversing each from
$[1:0]$ to $[0:1]$, the first two terminal values equal the next
initial values and the last terminal value equals $J$ times the
first initial value. The values are taken in the indicated coordinate
frames. Since automorphisms on each $\OO(1)^r$ are constant, an
isomorphism over the fixed triangle requires conjugacy of $J$.

The radical of $N_J$ is exactly $V$ by the displayed coefficient
matrices. An isomorphism therefore induces an equivalence of the
pencils on top and radical and thus an isomorphism of bundles.
Conversely simultaneous change of basis in the six blocks realizes
any conjugacy. No $N_J$ has a free summand since the square of the
augmentation ideal annihilates it. Restricting a stable isomorphism
of the $M_J$ to the first three factors gives a stable isomorphism of
$2^t$ copies of each $N_J$. Krull--Schmidt cancels the free summands
and then the common multiplicity. This proves part 1.

\section{From arbitrary tests to subschemes}
\subsection{Admissibility and comparison}
\begin{lemma}\label{lem:cone}
Let $H$ be a square-zero operator and $P$ commute with it.
On two copies take $(u,v)\mapsto(Hu,Pu+Hv)$. If $H$ is exact
(kernel equals image), so is this operator. If $P^2=0$, the converse
holds as well.
\end{lemma}
\begin{proof}
For a cycle write $u=Hu'$; then $v+Pu'$ is killed by $H$, so equals
$Hv'$, giving the desired preimage. Conversely if the homology of
$H$ is nonzero, the induced square-zero $P$ kills a nonzero class.
Take a representative $u$ and solve $Pu=Hv$. Then $(u,v)$ is a
cycle but its first coordinate prevents it from being a boundary.
\end{proof}

Work locally on the Artinian ring $R$. Write $D=\phi(w)$ in the
augmentation ideal. Flatness is equivalent to some linear coefficient
of $D$ being a unit. Indeed, with such a coefficient one can substitute
$D$ for that generator: writing $D=a+bT_i$ in the other variables,
$b$ is a unit and the substitution has an inverse. Conversely reduce
a flat map to the residue field. Multiplication by $D$ on the regular
module must there be exact. An element of the square of the augmentation
ideal cannot act exactly: induct on the number of variables, with the
zero-variable case immediate. Splitting off the last variable gives
Lemma~\ref{lem:cone} with $H$ multiplication by $a$ in the square
of the smaller augmentation ideal and $P$ multiplication by $b$ in
that ideal. In characteristic two $b^2=0$.

Tensor the nonnegative periodic resolutions of the factors over $k$,
then augment. This resolves $k$ by K\"unneth. In degree $m$ the free
generators $e_\nu$ have multi-indices of sum $m$ and differential
$\sum_{i:\nu_i>0}T_i e_{\nu-\mathbf e_i}$. On cochains this is
multiplication by the linear pencil in homogeneous polynomial notation.
The extra factors have coefficients in their regular module, with
cohomology only in degree zero, generated there by $\omega$.
For the first three factors the polynomial kernel on $U$ is zero by
the determinant. Thus all global classes are represented by
$V$-valued forms of degree $m$ in three variables times $\omega$.
Modulo boundaries, twisting \eqref{eq:bundle} and using
$H^1(\PP^2,\OO(m-1))=0$ gives
\begin{equation}\label{eq:sections}
 \HH^m(G,M_J)\simeq H^0(C,\EE_J(m)),\qquad
 \dim_k\HH^m(G,M_J)=3r(m+1).
\end{equation}

Write $D=\sum_i T_i b_i$ with $b_i\in A_R$ and denote the first
three linear coefficients of $D$ by $x,y,z\in R$. The periodic
resolution over $R[w]/w^2$ maps into the restricted base-changed
resolution by sending the degree $m$ generator to
$\sum_{|\nu|=m} b^\nu e_\nu$. The differential gives the factor $D$
and the augmentation is the identity. Since $V\omega$ is killed by
all $T_i$, only the augmentations of the $b_i$ enter evaluation.
Thus a representative $v$ maps to $v(x,y,z)\omega$ in
$L=\ker D/\im D$ on $R\otimes M_J$. Higher terms can still change
the boundaries.

\subsection{Removing the extra variables}
Put $S=R\otimes_k S_0$. Since any term with at least two of the first
three variables acts trivially, the test operator is
\[
 (u,v)\longmapsto (Hu,\ P_J(X,Y,Z)u+Hv),\qquad
 H\in(\epsilon_i)S,\quad X,Y,Z\in S ,
\]
where $X,Y,Z$ reduce to $x,y,z$ modulo the extra variables.
If an extra variable has unit linear coefficient in $H$, substitution
makes multiplication by $H$ exact and Lemma~\ref{lem:cone} gives $L=0$.
Otherwise some $X,Y,Z$ coordinate is a unit. Apply the independent
basis changes of Section 2 over $S$ on the top and bottom. Both
commute with scalar multiplication by $H$. The resulting operator,
and hence the isomorphism type of $L$ as an $R$-module, is independent
of $J$: it uses only unit blocks and the scalar $c=XYZ$.

\begin{lemma}\label{lem:bottom}
On this local factor define the ideal
\[
 I_*=\{a\in R:\ a\omega\in c\Ann_S(H)+HS\}.
\]
It contains $xyzR$. The image of the bottom $V_R\omega$ in $L$,
where $V_R=R\otimes_k V$, identifies with the pullback of the triangle
quotient to $\Spec(R/I_*)$ at $[x:y:z]$ in the indicated frame.
In particular its dimension is $r\dim_k(R/I_*)$.
\end{lemma}
\begin{proof}
A bottom vector is a boundary just when it is $P_Ju+Hv$ with $Hu=0$.
Unit blocks therefore kill every bottom multiple of $\omega$, because
$H\omega=0$. In each remaining coordinate the condition is exactly
membership of its coefficient in $I_*$. Also $c\omega=xyz\omega$.
The row changes on multiples of $\omega$ reduce to their values
modulo $(\epsilon_i)$, which are precisely row changes for the
specialized pencil. Reducing further modulo $I_*$ leaves its unit
blocks and a zero block. The resulting quotient of $V_R$ is therefore
the cokernel of the pencil over $R/I_*$, as claimed.
\end{proof}

For product rings discard zero targets and take the disjoint union
of the resulting finite schemes over $C$. Let $D_0\subset C$ be its
scheme-theoretic image, possibly empty. A section of a locally free
sheaf vanishes after pullback exactly when it vanishes on this image:
in local frames apply the definition of scheme image coordinatewise.
Consequently, with $\mathcal I_{D_0}$ the ideal on $C$,
\begin{equation}\label{eq:master}
 F_m^k=\dim_k L-3r(m+1)+
 h^0(C,\EE_J(m)\otimes\mathcal I_{D_0}).
\end{equation}
Both $D_0$ and the first two terms are independent of $J$. Here
$h^0$ denotes $k$-dimension. For the full $R$-span the bottom image
in Lemma~\ref{lem:bottom} is all that is reached: each local factor
has a unit coordinate whose $m$th power times arbitrary constant
vectors generates $V_R$, and idempotents separate factors. This
proves the assertion about $F_m^R$.

\section{Exactly one loop can survive}
\begin{lemma}\label{lem:loop}
For every finite subscheme $D_0$ of $C$, the section count in
\eqref{eq:master} depends on $J$ only through $r$ and the dimensions
of its eigenspaces at $k$-rational scalars.
\end{lemma}
\begin{proof}
Normalize the three lines. At a node the completed local ring is
$k[[a,b]]/(ab)$. For a proper finite-colength ideal its two projections
are $(a^i),(b^j)$ with $i,j\ge1$. Multiplying lifts by $a$ and $b$
shows it contains both pure next powers. Thus after removing those
orders, the leading pair is either unrestricted or lies on a line
of nonzero ratio: its subspace in $k^2$ projects onto each factor.
This is also sufficient, as the higher terms are free. At a node
outside $D_0$ one simply retains the original matching of values.
All computations may be made after completion since the quotient
by the ideal has finite length.

For bundle-valued sections apply this in a common local frame. Returning
to the two branch frames inserts the original transition matrix in
the leading relation; derivatives of frame changes do not enter.
On each line subtract the projected orders at nodes and the divisor
at smooth points from $\OO(m+1)$. The remaining sections are $r$
copies of sections of $\OO(b_i)$ for an integer $b_i$ on that line,
since every line is a split $\PP^1$. Choices of trivializations
multiply the endpoint relations by nonzero elements of $k$.
This includes non-rational smooth support.

If $b_i<0$ both endpoints are zero; if $b_i=0$ they are tied by
the constant section; if $b_i>0$ they are freely and independently
prescribed, with kernel dimension $r(b_i-1)$. Link endpoints by the
retained node relations, and tie the pairs of a degree-zero line.
This is a subgraph of a six-cycle. Unless the entire cycle remains,
it is a forest: propagate changes of bases from a root in each tree
to remove all invertible transitions. Forced zeros stay zero.
In the full cycle the only freedom is a vector fixed by $\gamma J$
for a scalar $\gamma\in k^\times$, by \eqref{eq:rows} and traversal
in the displayed order. This proves the lemma.
\end{proof}

\section{Shared scalars restore the missing lengths}\label{sec:repair}
Let $B$ be a finite nonzero commutative $k$-algebra and $\tau$ a unit
in it. Put $a_0=m+1$, and form a single test with
\[
 R=\prod_{i=1}^3 B[q]/(q^{a_0}-u_i),\qquad
 (u_1,u_2,u_3)=(\tau^{-1},1,1).
\]
Embed $B$ diagonally. On line $i$ use its coordinates $(a,b)=(1,q)$
as in Section 2, setting the other coordinate to zero. Use the linear
test with these three coefficients and extra coefficients zero. It is
flat, and the test scheme lies off the nodes because $q$ is a unit.
There is no requirement that the polynomials have distinct roots.

\begin{proposition}\label{prop:repair}
For this test,
\[
 F_m^B=(2^{t+1}-1)3r a_0\dim_k B+
       \dim_k\ker(J-\tau I:B^r\to B^r).
\]
\end{proposition}
\begin{proof}
Here $H=0$ and $XYZ=0$. There are $r$ residual pairs with zero
differential over $S$, so $\dim_k L=2^{t+1}r\dim_k R$. The $B$-span
is the image of $B\otimes_k H^0(C,\EE_J(m))$, of source dimension
$3r a_0\dim_k B$. Scalar extension from $k$ preserves the gluing
equations. A section in its kernel on line $i$ must be
$(b^{a_0}+u_i a^{a_0})v_i$, $v_i\in B^r$, by monic division in the
coordinate $q$. Its initial value is $u_iv_i$, its terminal value $v_i$.
Hence $v_1=u_2v_2$, $v_2=u_3v_3$, $v_3=Ju_1v_1$.
The last vector is arbitrary in $\ker(J-\tau I)$ and determines
the others. Subtracting the image dimension proves the formula.
\end{proof}

With $B=k$ and $\tau$ varying, this proves the necessity in part 2
of Theorem~\ref{thm:main}; sufficiency follows from
Lemma~\ref{lem:loop} and \eqref{eq:master}.
For part 3 take $B=k[T]/f^s$ and $\tau=\bar T$ for each monic
irreducible $f\ne T$ and $s\ge1$. Write $k^r_J$ for the $k[T]$-module on which $T$ acts by $J$.
A vector in $B^r$ killed by $J-\bar T$ is equivalently a homomorphism
$B^\vee\to k^r_J$, using the dual multiplication action. The pairing
given by the top coefficient of the product modulo $f^s$ identifies
$B^\vee$ with $B$ as a module: multiply any nonzero representative
of degree $i$ by $T^{s\deg f-1-i}$ to see nondegeneracy.
A map from $B$ to $k^r_J$ is determined by the image of one, which may be any vector killed by $f(J)^s$.
Thus, for elementary-divisor counts $c_{f,l}$,
\begin{equation}\label{eq:diff}
 K_f(s)=\dim_k\ker(J-\bar T I)=(\deg f)\sum_l c_{f,l}\min(s,l).
\end{equation}
Indeed a primary cyclic summand for another polynomial contributes
zero, and on $k[T]/f^l$ the annihilator of $f^s$ has the indicated
dimension. With $K_f(0)=0$, the quantity
$2K_f(s)-K_f(s-1)-K_f(s+1)$ equals $(\deg f)c_{f,s}$.
The elementary-divisor theorem now gives similarity over $k$.
For $f=T-\lambda$ this reduces to a chain:
writing $\bar T=\lambda+\eta$, $\eta^s=0$, the coefficients of a
kernel vector satisfy $(J-\lambda I)v_0=0$ and
$(J-\lambda I)v_i=v_{i-1}$ for $1\le i<s$. The last coefficient
determines the chain. This proves Theorem~\ref{thm:main}.

\section{Examples and limits}
\begin{corollary}\label{cor:pair}
In every rank $d\ge3$ there are equal-dimensional, stably nonisomorphic
modules giving identical $F_m^k$ on all tests in all positive degrees,
even if one first extends the ground field arbitrarily and repeats
the ground-field tests there.
\end{corollary}
\begin{proof}
If $\lambda\in k\setminus\{0,1\}$, take Jordan sizes $(1,3)$ and
$(2,2)$ at $\lambda$. The eigenspace dimensions agree after any field
extension. The nilpotent parts may be written
\[
 (a,b,c,d)\longmapsto(0,c,d,0),\qquad
 (a,b,c,d)\longmapsto(c,d,0,0).
\]
Their squares have ranks one and zero. The modules have dimension
$24\cdot2^t$. For a construction over every $k$, take multiplication
by $T$ on $k[T]/f\oplus k[T]/f^3$ and on $(k[T]/f^2)^{\oplus2}$
with $f=T^2+T+1$. The polynomial is separable, excludes zero and
one, and over a splitting field gives the two patterns at each root.
They remain nonsimilar and have equal eigenspace dimensions over every
extension, since ranks are unchanged on passing to a splitting field.
\end{proof}

The shared tests separate the first pair already at $s=2$: the two
kernel dimensions are three and four. There is no contradiction with
field extension or arbitrary finite targets. The source now includes
nilpotent coefficients, constrained to be the \emph{same} across all
three components. Independent local coefficients would again erase
the difference. More generally, partitions of the same integer into
the same number of parts yield indistinguishable families of unbounded
cardinality at a fixed allowed eigenvalue.

\paragraph{Verification boundary.}
Lean certificates address the cone argument and bottom boundary test,
the endpoint reduction after the component degrees are supplied,
the four-coordinate eigenvector comparison, and the numerical
reconstruction from \eqref{eq:diff}. They do not derive the sheaf
presentation, comparison of resolutions, node reduction or the full
theorem. Finite matrix checks cover examples of ordinary, nonlinear
and shared-scalar tests. Neither is a substitute for the general proof.

\paragraph{Method and reproducibility.}
OpenAI language models were used to develop arguments, draft the text,
search for references, perform independent AI checks and prepare the
Lean and Python tests. The
\href{https://github.com/JA20261201/MATH/tree/653c006f6355c6335a058ebab08c7102d33e9cc5/publications/2027-01-02/groups/TriangleMonodromy}{versioned verification package}
contains the scripts, Lean sources, test commands and expected output.
Its reference manuscript has the same mathematical text; this edition
adds the contributor name and this paragraph. Neither the finite checks
nor the selected formal proofs certify the full paper.

\end{document}